\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[colorlinks=true,citecolor=blue,urlcolor=blue,linkcolor=black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={On Turán’s Conjecture for the Sensitivity of Graph Properties},pdfauthor={Yousef M. Alhamdan}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{conjecture}{Conjecture (Tur\'an)}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\title{On Turán’s Conjecture for the Sensitivity of Graph Propertiess}
\author{\textbf{Yousef M. Alhamdan}\thanks{The author is supported by a doctoral scholarship from Umm Al-Qura University (UQU) through the Saudi Arabian Cultural Mission (SACM).}\\[4pt]
Texas A\&M University\\
\href{mailto:ymhamdan@tamu.edu}{\textcolor{black}{\texttt{ymhamdan@tamu.edu}}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{empty}
\begin{abstract}
We prove that every nontrivial graph property on $n\ge1952$ vertices has sensitivity at least $s(f)\ge\ceil{649n/976}$. This improves the bound of $\floor{n/2}$ established by Karpas \cite{karpas} for sufficiently large $n$. 
\end{abstract}

\vfill

\begin{quote}
\small

\noindent\textbf{AI Disclosure.}
The mathematical arguments were developed through iterative 
prompting of OpenAI's GPT-6.2 and GPT-6.3 Astra models. 
These models also assisted in drafting, revising, and 
formalizing the proofs under the author's direction. 
The Lean formalization was checked on the author's computer, 
and the main theorem passed a complete build and axiom audit. 
The present exposition was reorganized based on this 
formalization. The author takes full responsibility 
for the manuscript and its mathematical claims.

\medskip

\noindent\textbf{Manuscript Status.}
This manuscript is a work in progress and will undergo 
further revision and refinement. A finalized version 
will be made publicly available on arXiv.

\end{quote}

\clearpage

\section{Introduction}\label{intro}
Sensitivity is a basic complexity measure of Boolean functions: it measures the largest number of individual input coordinates whose alteration changes the function value at one input. Cook and Dwork introduced this measure in the study of parallel computation~\cite{cookdwork}; see also Cook, Dwork and Reischuk~\cite{cookdworkreischuk}. For graph properties, the input coordinates correspond to unordered pairs of vertices, and the symmetry under vertex permutations imposes substantial restrictions on low-sensitivity functions.

Tur\'an~\cite{turan} initiated the study of sensitivity in this setting. In 1984 he proved the lower bound $\lfloor n/4\rfloor$ for every nontrivial property of a graph on $n$ vertices and proposed the following conjecture.
\begin{conjecture}
For every nontrivial graph property $f$ on $n$ vertices, $s(f)\ge n-1$.
\end{conjecture}
The bound would be tight: consider the property that the graph contains an isolated vertex, the example given by Tur\'an~\cite[p.~153]{turan}. If a graph has no isolated vertices, a sensitive deletion must remove an edge incident with a vertex of degree one. There are at most $n-1$ such edges: the leaf edges form a forest. If there is exactly one isolate, connecting it to any other vertex gives a sensitive addition; with two isolates at most one addition is sensitive, and with more than two none is sensitive. Thus the sensitivity is exactly $n-1$ for $n\ge2$.

In 1985 Wegener~\cite{wegener} proved Tur\'an's conjecture for nontrivial monotone graph properties. This does not address the general case, in which adding an edge can change the value in either direction. Sun~\cite[Theorem~1, p.~3524]{sun} improved the general lower bound to $6n/17$ in 2011. His proof uses isomorphic single-edge changes and the structure of graphs with many isolated vertices. Gao, Mao, Sun and Zuo~\cite[Theorems~1--3, p.~84]{gao} subsequently studied the bipartite analogue, including a $\max\{\ceil{n/2},\ceil{m/2}\}$ bound for properties of $n\times m$ bipartite graphs. Their bipartite definition preserves each vertex class and differs from the ordinary graph-property model studied here. In a 2016 arXiv preprint, Karpas~\cite[Theorem~1, p.~2]{karpas} presented a proof of the lower bound $\lfloor n/2\rfloor$ for every nontrivial graph property when $n$ is sufficiently large, using the structure of inclusion-minimal positive graphs. The theorem below improves this general lower bound.

\subsection{Our result}
\begin{theorem}\label{main}
For every integer $n\ge1952$ and every nonconstant Boolean graph property on $[n]$,
\[
 s(f)\ge\left\lceil\frac{2n-10}{3}\right\rceil .
\]
\end{theorem}
In particular, $s(f)\ge\ceil{649n/976}\ge\ceil{33n/50}$, since $(2n-10)/(3n)$ increases with $n$ and equals $649/976$ at $n=1952$. Relative to Karpas's bound, the asymptotic coefficient increases from $1/2$ to $2/3$, without any monotonicity hypothesis. The conjectured bound remains $n-1$.

\subsection{Proof overview}
We build on the minimal-graph approach of Karpas~\cite[Definition~2.9 and the proof of Theorem~1, pp.~4--12]{karpas}. In particular, if sensitivity is small, a minimal positive graph is sparse, but it must still possess a highly constrained collection of components. Our proof uses this observation in three stages.
\begin{enumerate}
\item We rule out small tree components by constructing partially completed copies on isolated vertices. Deleting a suitable edge from a positive graph then produces a negative graph with many distinct additions restoring positivity. The counts generalize the isolated-vertex replacement argument in Sun~\cite[Lemma~7, p.~3525]{sun} and Karpas~\cite[Lemma~3.1, p.~4]{karpas}, and extend Sun's two-family product count~\cite[proof of Theorem~1, Case~2(a), Fig.~2, p.~3528]{sun} to more complicated component structures. We next eliminate star forests using the two-center configuration representation and a label-propagation strategy related to Gao et al.~\cite[Section~3, pp.~86--88]{gao}.
\item We choose a small set of vertices $B$ such that the graph induced outside $B$ is a star forest. A lexicographic minimum of star counts and their incidences with $B$ guarantees that a collection of edge deletions stays sensitive while we construct new stars. We represent each outside vertex by its neighborhood in $B$ and use an extremal argument to prescribe these neighborhoods without changing the function value. A related neighborhood-modification strategy using a decreasing potential appears in Gao et al.~\cite[Lemma~1, pp.~85--86]{gao}; here the target masks are arbitrary and the original star edges and links are protected.
\item We combine copies and count the available additions using their interchangeable centers and leaves. For the largest remaining star sizes, exchanging a center with a vertex of $B$ yields a stronger counting inequality. A repeated-neighborhood argument removes the final exceptional case. The use of isomorphic graphs to compare labels is in the spirit of Karpas~\cite[Claims~5--6, pp.~11--12]{karpas}; the masked-copy construction and the exchange inequality here are different.
\end{enumerate}
Although our proof is inspired by the minimal-graph approach and tree-construction techniques developed by Karpas, it is self-contained with respect to the earlier sensitivity bounds: Karpas's lower-bound theorem is not used as a hypothesis or as an intermediate result. All structural estimates required for our main result are established below. The cited earlier papers supply historical context, definitions, and methodological precedents.

\section{Preliminaries}\label{prelim}
\subsection{Graph properties and sensitivity}
For integers $n\ge 2$, write $[n]=\{1,\ldots,n\}$ and $\mathcal E_n=\binom{[n]}2$ for all unordered pairs of distinct elements of $[n]$. All graphs are simple, undirected, and have vertex set $[n]$ unless otherwise specified. Identify a graph $G=([n],E(G))$ with its edge-indicator vector in $\{0,1\}^{\mathcal E_n}$. The permutation group $S_n$ acts on graphs by relabeling vertices. Graphs $G,H$ are isomorphic, written $G\cong H$, if a vertex permutation maps $E(G)$ onto $E(H)$.

\begin{definition}[Graph property]
A Boolean function $f:\{0,1\}^{\mathcal E_n}\to\{0,1\}$ is a \emph{graph property} if $f(G)=f(\pi G)$ for every graph $G$ and every $\pi\in S_n$. It is \emph{nontrivial} if it is nonconstant. It is monotone increasing if $f(G)\le f(H)$ whenever $E(G)\subseteq E(H)$, and monotone decreasing if the reverse inequality holds.
\end{definition}
This is the standard model of Sun~\cite[Definition~6, p.~3525]{sun}, Gao et al.~\cite[Definition~2, p.~84]{gao}, and Karpas~\cite[Definition~2.6, p.~3]{karpas}.

For a pair $e\in\mathcal E_n$, let $G\triangle e$ denote the graph obtained by toggling $e$. If $e\notin E(G)$ we write $G+e$, and if $e\in E(G)$ we write $G-e$. More generally, a subgraph in a comparison of function values is always spanning, so edge deletion leaves the vertex set unchanged.

\begin{definition}[Sensitivity]
For a Boolean function $F:\{0,1\}^{N}\to\{0,1\}$, let $s(F,x)=|\{i\in[N]:F(x)\ne F(x\oplus e_i)\}|$, where $e_i$ is the $i$th unit vector. Its sensitivity is $s(F)=\max_x s(F,x)$. In the graph setting this becomes
\[
s(f,G)=|\{e\in\mathcal E_n:f(G\triangle e)\ne f(G)\}|,\qquad
s(f)=\max_G s(f,G).
\]
A pair counted in $s(f,G)$ is called sensitive at $G$.
\end{definition}
See Sun~\cite[Definition~2, p.~3525]{sun}, Gao et al.~\cite[Definition~1, p.~83]{gao}, and Karpas~\cite[Definition~2.1, p.~2]{karpas}.

\subsection{Graph terminology}
For standard graph-theoretic terminology and elementary facts about degrees, trees, connected components, matchings and vertex covers, see Diestel~\cite[Chapters~1--2]{diestel}.

A vertex cover is a set meeting every edge; the matching number is the largest size of a matching. A nontrivial component contains at least one edge. A component isomorphic to $P_2$ is a \emph{pair}, and one isomorphic to $P_3$ is a \emph{triple}; either is a \emph{small component}. Here $P_j$ denotes the path on $j$ vertices. A leaf has degree one and an isolate has degree zero. A star of size $t$ is $K_{1,t}$ with a designated center; its size counts edges. A star forest is a disjoint union of stars and isolates. We use the elementary facts that a tree on $v$ vertices has $v-1$ edges and a connected graph with a cycle has at least $v$ edges.

\subsection{Minimal positive graphs and sensitive changes}
A graph is \emph{positive} if $f(G)=1$ and \emph{negative} otherwise. Replacing $f$ by $1-f$ preserves sensitivity and nontriviality, so assume $f(\varnothing)=0$. Nontriviality then ensures the existence of a positive graph. Following Karpas~\cite[Definition~2.9, p.~4]{karpas}, a positive graph is \emph{minimal} if every proper spanning subgraph is negative. Every positive graph contains a minimal positive subgraph (choose an edge subset of minimum cardinality). Each edge of a minimal positive graph is a sensitive deletion, so the graph has at most $s(f)$ edges.

The following counting principle makes explicit the use of sensitive deletions together with isomorphic additions in Karpas~\cite[Claim~3, pp.~8--9]{karpas}.

\begin{lemma}[Sensitivity budget]\label{budget}
Suppose $s(f)\le s$. Let $A,D\subseteq\mathcal E_n$ be disjoint. Suppose every edge of $D$ is sensitive at $G$, all $f(G\triangle e)$ for $e\in A$ have the same value, and $|A|+|D|>s$. Then every edge in $A$ is insensitive at $G$.
\end{lemma}
\begin{proof}
If their common value differs from $f(G)$, all coordinates of $A\cup D$ are sensitive at $G$, giving $s(f,G)\ge |A|+|D|>s$.
\end{proof}

The common value condition holds in particular when the modified graphs are isomorphic. An addition to a negative graph that yields a positive graph is called a \emph{repair}. Two disjoint vertex sets of sizes $a,b$ give $ab$ distinct possible joins when the edges are absent; if all are repairs, we call this a repair rectangle. The product count for two interchangeable families of leaves already appears in Sun~\cite[proof of Theorem~1, Case~2(a), Fig.~2, p.~3528]{sun}; our terminology covers the more general constructions below. All sensitivity counts below concern distinct flips at a single graph.

For example, if $G$ has a leaf $v$ adjacent to $u$ and $i$ isolated vertices, a sensitive deletion of $uv$ implies $s(f)\ge i+1$: in $G-uv$, joining $u$ to any of the $i+1$ now available isolated vertices restores an isomorphic copy of $G$. This is the leaf replacement lemma of Sun~\cite[Lemma~7, p.~3525]{sun} and Karpas~\cite[Lemma~3.1, p.~4]{karpas}. We will use the same symmetry principle with several interchangeable centers and leaves.

\subsection{Contradiction setup}\label{setup}
Assume Theorem~\ref{main} fails. Put
\[
 s=\floor{(2n-11)/3},\quad x=\sqrt{s},\quad h=\floor{x}+1,
 \quad d=s/12-9,\quad D_0=s/6-15.
\]
Since sensitivity is integral, failure of the theorem gives $3s(f)<2n-10$, equivalently $3s(f)\le2n-11$; hence $s(f)\le s$. Since $n\ge1952$, $s\ge1296$. In particular,
\begin{equation}\label{gap}\tag{1}
 \Delta=2n-3s\ge11,\qquad n=3s/2+\Delta/2,\qquad x\ge36.
\end{equation}
We use $s$ as a global upper bound, not necessarily the actual sensitivity. The thresholds $d,D_0$ are real numbers; component sizes are integers.

\section{Excluding small tree components}\label{trees}
Assume (1) throughout. We use the tree-growth idea of Karpas~\cite[Definition~2.10, p.~4; Algorithm~2 and Claims~3--4, pp.~8--10]{karpas}, but grow several copies simultaneously and use their combined repair counts.

A minimal graph containing a pair has fewer than $\sqrt{2s}$ isolates: deleting the pair gives a negative graph with $i+2$ isolated vertices, and joining any two restores the positive isomorphism type. Thus $\binom{i+2}{2}\le s$, whereas $\binom{i+2}{2}>i^2/2$. This is the isolated-edge argument of Sun~\cite[proof of Theorem~1, Case~1(a), p.~3527]{sun} and Karpas~\cite[Lemma~3.2, part~2, p.~11]{karpas}, applied with the present sensitivity budget.

\begin{lemma}\label{small}
Every minimal positive graph containing a small component has fewer than $3x$ isolates. A minimal positive graph without small components has no nontrivial tree component with at most $d$ edges.
\end{lemma}
\begin{proof}
First, any minimal graph with a small component has fewer than $3x$ isolates. It suffices to treat a minimal graph $G$ with a triple and $i\ge3x$ isolates. Add $m=\floor{x/2}$ disjoint edges on isolates, one at a time. At any positive stage every minimal positive subgraph still has at least $2x$ isolates, so it ignores all new pairs and equals $G$. A subgraph retaining a new edge would contain a pair, contrary to the pair bound. Each next addition has at least $\binom{\ceil{2x}}{2}\ge x(2x-1)>x^2=s$ equivalent choices among isolates and therefore preserves positivity by Lemma~\ref{budget}. Delete a leaf edge of the original triple at the end. This is negative: any minimal positive subgraph would still have at least $2x$ isolates and would discard all added pairs, leaving a proper subgraph of $G$. Each endpoint of any of the $m+1$ designated pairs can be joined to any of the $i-2m+1$ available isolates to restore the positive graph up to permutation. This gives $2(m+1)(i-2m+1)>x\cdot2x>s$ repairs.

Now suppose the second assertion fails. Choose the least positive tree size $c$ in edges among minimal graphs without small components. Thus $3\le c\le d$. In a witness $G$ let $e$ count edges, $i$ isolates and $p$ nontrivial trees. Then $p\le s/c$ because each tree has at least $c$ edges; also $i\ge n-e-p$ by summing the edge counts of tree and cyclic components. Remove a leaf of the chosen tree to define a tree $U$ on $c$ vertices rooted at the neighbor of that leaf.

Keep $G$ intact. We grow $m$ disjoint copies of $U$ on isolates. Put $A=n-p-s-mc$. It suffices to ensure $A>3x$ and $(m+1)(A+1)>s$; in particular $i\ge mc+A$ provides enough vertices.
\begin{itemize}
\item[$\bullet$] For $3\le c\le6$ take $m=6$. At $c=3$, $A\ge s/6-12.5>s/7$. For $4\le c\le6$, $A\ge s/4-30.5>s/7$. Both bounds follow from $n\ge3s/2+5.5$ and $p\le s/c$.
\item[$\bullet$] For $7\le c\le d$ take $m=2$. By convexity of $s/c+2c$ on $[7,d]$, $p+2c\le\max(s/7+14,s/d+2d)\le s/6-3$: the first endpoint uses $s/42\ge17$, and the second uses $s/d<14$ and $2d=s/6-18$. Hence $A\ge s/3+8.5$.
\end{itemize}
In both cases the required inequalities hold: $s/7>3x$ because $x\ge36$, and the respective bounds $A>s/7$ or $A>s/3$ give $(m+1)(A+1)>s$. At every positive stage any minimal positive subgraph has at least $i-mc\ge A$ isolates, hence no small component. It ignores each new tree by minimality of $c$, so equals $G$. Therefore all $e$ original deletions are sensitive. Grow each copy from an isolate, attaching one new vertex at a time in a rooted tree order. Before any attachment fewer than $mc$ vertices have been used for the copies. The at least $i-mc+1$ equivalent choices force positivity since $e+i-mc+1\ge s+A+1$. Deleting the original leaf edge at the end is negative by the same retention argument: a minimal positive subgraph would have to equal $G$, although that edge is absent. There are now $m+1$ identical rooted copies of $U$ and at least $i-mc+1$ isolates. Permuting the rooted copies and independently the isolates shows that all $(m+1)(i-mc+1)>s$ joins from a root to an isolate are repairs.
\end{proof}

\begin{lemma}\label{pair}
No minimal graph contains a small component.
\end{lemma}
\begin{proof}
Suppose otherwise. Among such graphs maximize the number $i$ of isolates, then minimize the matching number $\nu$, then minimize the maximum number $\rho$ of vertex-disjoint copies of $P_3$ as subgraphs. Both packing numbers are additive over components and cannot increase under edge deletion. Write $G$ for the chosen graph, $p$ for its number of pairs and $t$ for its number of triples. We have $i<3x$. Every other nontrivial component on $v$ vertices has at least $3v/4$ edges: for $v\ge4$ use connectivity, and for $v=3$ the only remaining case is a triangle. Therefore
\[
 s\ge p+2t+3(n-i-2p-3t)/4,\qquad t\ge3(n-i)-4s-2p.\tag{2}
\]

\paragraph{Two repair rectangles.}
The two constructions below extend the product-count mechanism of Sun~\cite[Fig.~2, p.~3528]{sun} to pair and triple packings.

Put $k=\floor{x/\sqrt2}+1$. Select components as described below and let $R$ be the unchanged remainder of $G$, including the original isolates. Write $V$ for the selected vertex set. On $V$ build a forest $X$ consisting of two trees (with all vertices outside $V$ isolated when viewed as a spanning graph). We write $R+X$ for the union of edge sets on disjoint supports; $R$ uses no vertex in $V$. For either construction take one of the specified joins $e$ and write $J=X+e$. All specified joins produce isomorphic trees by permuting arms and, for a left triple, swapping its tips. A tip here is the free end of a path attached to a root. The rectangle has one row per allowed left tip and one column per allowed right tip. Each entry represents adding the corresponding edge. Each $J$ can be partitioned into copies of the selected components.

\paragraph{Pair case.}
If $5p>2i+12h-7$, select $2h+1$ pairs (indeed $5p>12h-7>10h$, as $h\ge37$). Use the vertices of one pair as separate roots. Attach $h$ pairs to each root, each by an edge to one endpoint. Each tree has order $2h+1$, so $\nu(R+X)<\nu(G)$. Join a free tip on one side to a free tip on the other. There are $h^2>s$ choices. Take the join in a matching, match each root to the inner endpoint of its chosen arm, and keep the other pairs. This is a perfect matching of $J$.

\paragraph{Triple case.}
Otherwise $5p\le2i+12h-7$. We claim
\[
 t-2i-p-3k>0. \tag{T}
\]
By (2) the left side is at least $s/2+10.5-5i-3p-3k$. If $p=0$, then $5i+3k<(15+3/\sqrt2)x+3$. If $p>0$, the pair bound $i<\sqrt2 x$ gives
\[
 5i+3p+3k\le (31/5)i+(36/5)h-4.2+3k
 <\bigl((31/5)\sqrt2+36/5+3/\sqrt2\bigr)x+6<18.1x+6.
\]
Both estimates suffice since $x\ge36$ and $x^2/2-18.1x+4.5$ and $x^2/2-17.2x+7.5$ are positive and increasing there. In particular $t\ge2k+1$ since $k\ge24$.

Select $2k+1$ triples. Replace one by a single vertex $u$ and an edge $vw$. Attach $k$ triples to $u$ by edges to their centers, and $k$ triples to $v$ by edges to one endpoint of each. The centers together with $v$ meet all edges, so $\nu(R+X)\le\nu(G)$. The orders $3k+1$ and $3k+2$ give $\rho(R+X)<\rho(G)$.

Choose a left triple $a$--$b$--$c$ with center $b$, and a right triple $d$--$e$--$g$ attached by $vd$. Join either left tip, say $c$, to $g$. The affected vertices partition into
\[
 (u,b,a),\qquad(w,v,d),\qquad(c,g,e).
\]
Keep every other triple. There are $2k^2>s$ joins.

\paragraph{The negative input.}
For any spanning subgraphs $H\subseteq R$ and $F\subseteq X$, $H+F$ is negative. Indeed a minimal positive subgraph with a small component must have exactly $i$ isolates by maximality, which contradicts the matching or path packing comparison. One without small components must discard all selected edges, by Lemma~\ref{small}, since every nontrivial subcomponent of either half is a tree and
\[
 \max(2h,3k+1)\le d.
\]
Indeed $2h\le2x+2$ and $3k+1\le3x/\sqrt2+4$; both are at most $x^2/12-9$ at $x=36$, and the differences increase for $x\ge36$. The resulting minimal positive subgraph would lie in $R$, a proper spanning subgraph of $G$, contradicting minimality.

\paragraph{Restriction claim.}
Every minimal positive subgraph of $R+J$ has a small component. Suppose otherwise, and choose a minimal positive subgraph without small components using the fewest edges $b$ in $R$. Write it as $H+F$, with $H\subseteq R$ and $F\subseteq J$. The joining edge belongs to $F$, since every subgraph of $R+X$ is negative. Every edge of $F$ lies in its component containing the joining edge: any other nontrivial component would be a tree contained in a half of $X$, forbidden by Lemma~\ref{small}. All nontrivial tree components of $H$ have more than $d$ edges. Since $s/d<14$, at most thirteen exist, so $H$ has at most $b+13$ nonisolated vertices.

Grow the connected part of $F$ to the prescribed tree $J$, attaching one new vertex at a time and keeping $H$ fixed. Every selected graph remains a subgraph of $J$. There are at least
\[
 n-b-13-|V|>s-b+3x
\]
isolates at every stage: $|V|\le\max(4h+2,6k+3)\le6x+9$, and $x^2/2-9x-16.5>0$ for $x\ge36$. At a positive stage, every background deletion is sensitive. Otherwise a minimal positive subgraph after the deletion has more than $3x$ isolates, hence no small component, and is contained in $R+J$ with fewer than $b$ background edges, contrary to the choice of $b$. An edge to a new vertex of $J$ is one of the equivalent choices of joining the prescribed attachment vertex to a currently isolated vertex. Lemma~\ref{budget} forces it, since these choices together with the $b$ deletions exceed $s$. At completion $H+J$ is positive. But $H+X$ is negative with more than $s$ repairs. This proves the restriction claim. The same repair count also shows that $H+J$ is negative for every $H\subseteq R$.

\paragraph{Common growth argument.}
Relabel $X$ and $J$ on the selected vertices, fixing all other vertices, so that the partition of $J$ into small components coincides with the original partition $T$; regard $T$ as the union of its block edges in $J$. Initially $R+T=G$ is positive. Maintain a positive graph $H+K$, where $H\subseteq R$ and $T\subseteq K\subseteq J$, together with a component $C$ of $K$ such that all selected components outside $C$ are untouched blocks of $T$. Initially take any one block as $C$. If $C\ne V$, connectedness of $J$ gives an edge $uv$ from $u\in C$ to $v$ in an untouched block. We will show that this edge can be added while retaining positivity, possibly after reducing $H$. This enlarges $C$ by that block, leaving other blocks unchanged. Eventually $C=V$ and $K=J$ (a connected spanning subgraph of a tree is the tree itself). This contradicts the preceding claim.

At every positive stage in this block-by-block construction the isolates are exactly the original isolates. All original isolates remain isolated because edges are only added within $V$ and background edges may be deleted. A minimal positive subgraph has a small component by the restriction claim, so its isolate count is at most $i$ by extremality. Thus no new isolate is created. In particular all original pairs and triples in the background survive intact, since deleting any of their edges would create an isolate.

\paragraph{Pair attachments.}
Here $|V|=4h+2$, and $T$ is the perfect matching $M$ of $J$, with $2h+1$ edges. Before an attachment reduce the background to a minimum-size subset $H$ of the current background preserving positivity with $K$ fixed. Put $b=|E(H)|$ and let $P$ count pair components in $H$. We have $P\ge p-(2h+1)$. All $b$ background deletions are sensitive.

All edges of $M$ are sensitive as well, and none belongs to the background. A tree has at most one perfect matching (two distinct perfect matchings have an alternating cycle in their symmetric difference; see Diestel~\cite[Chapter~2]{diestel}). Deleting any edge of $M$ therefore leaves a selected graph with matching number below $2h+1$. A minimal positive subgraph after deletion would still have a small component and exactly $i$ isolates, but its matching number would be strictly smaller than $\nu(G)=\nu(R)+(2h+1)$, since the background is contained in $R$. This contradicts the choice of $G$.

The background has $n-i-4h-2$ nonisolated vertices, so by connectivity
\[
 b\ge P+\tfrac23(n-i-4h-2-2P).
\]
The prescribed attachment belongs to an orbit of $2(P+1)$ additions: join $u$ to either endpoint of any background pair or the designated untouched pair. Permuting these disjoint pairs and their endpoints fixes the active component. All additions are absent and distinct, and disjoint from the sensitive deletions. Three times the combined count is at least
\[
\begin{aligned}
 3[b+2h+1+2(P+1)]&\ge2n-2i-2h+5+5P\\
 &\ge2n-2i-12h+5p\\
 &\ge3s+11-2i-12h+5p>3s,
\end{aligned}
\]
by the pair-case condition. Lemma~\ref{budget} forces the desired addition.

\paragraph{Triple attachments.}
Keep $H=R$ fixed. The completed tree $J$ has at least $3k-4$ distinct leaf edges: each of the $k-1$ left arms not involved in the join contributes two, and each of the $k-1$ uninvolved right arms contributes one, already giving $3k-3$. Each of these distinct final leaf edges is present and incident to a leaf at every intermediate $K$: $T\subseteq K$ ensures its leaf is nonisolated, while $K\subseteq J$ ensures it has no second edge. The original selected triples have $2(2k+1)=4k+2$ leaf edges, so the leaf-edge count on $V$ decreases by at most $(4k+2)-(3k-4)=k+6$. Background leaf edges are unchanged.

The degree sum gives at least $2(n-i)-2s$ degree-one vertices in $G$. Exactly the pair components count a leaf edge twice, so $G$ has at least $2(n-i)-2s-p$ distinct leaf edges. At a positive stage each remaining leaf edge is sensitive, since deleting it would create an isolate, incompatible with a minimal positive subgraph with a small component. The restriction claim excludes all other minimal positive subgraphs. Hence there are at least $2(n-i)-2s-p-k-6$ sensitive deletions.

There are at least $t-(2k+1)+1=t-2k$ equivalent additions joining $u$ to the corresponding vertex of a background triple or of the designated untouched triple. Permuting these components and their tips if necessary preserves the rest of the graph. These distinct additions and the leaf deletions total at least
\[
 2(n-i)-2s-p-k-6+t-2k
 \ge s+5+t-2i-p-3k>s
\]
by (T) and (1). The next attachment is forced positive by Lemma~\ref{budget}. The common growth argument now gives the contradiction in both cases.
\end{proof}
\section{Star components and star forests}\label{starforests}
When comparing two stars we call a vertex adjacent to both centers shared, and one adjacent to just its own center private. A fresh leaf is supplied by an unused isolate. All minimal graphs now have at most thirteen nontrivial tree components because each has more than $d$ edges and $s/d<14$.

\begin{lemma}\label{shortstar}
No minimal graph has a star component of positive size at most $D_0$ in edges.
\end{lemma}
\begin{proof}
Assume otherwise and take the smallest positive star size $t$ in any minimal graph. Let the witness have $E$ edges and $I\ge n-E-13$ isolates. On isolates grow two disjoint stars, each to size $t-1$ (extending the tree-construction strategy in Karpas~\cite[Algorithm~2, p.~8]{karpas} to two copies). Every positive stage has all $E$ original deletions sensitive, since a minimal positive subgraph must ignore both smaller stars and hence equal the original graph. Each step is forced positive by the equivalent fresh choices since
\[
 E+I-2t\ge n-13-2D_0>s .
\]
Here $t\ge3$ by Lemma~\ref{pair}. Before the last addition to either copy there are at least $I-2t+1$ fresh choices. The displayed inequality is stronger than needed for Lemma~\ref{budget}, and in particular ensures enough isolates. We may stop at any prescribed pair of sizes below $t$.

Delete an original star edge after both copies have reached size $t-1$. This gives a negative graph with three equal stars and $I-2t+1$ designated isolates. Each join from any center to any of these isolates repairs it. If $E+t\le s$, then $I-2t+1\ge n-s-12-t\ge s/3+8.5>s/3$, a contradiction.

Otherwise use the positive stage with sizes $t,t-1,t-2$. Its $t$ joins from the smallest center to a leaf of the largest star preserve positivity since $E+t>s$. Consequently in the negative graph every join from one center to a private leaf of a different star repairs it. In both descriptions the two involved stars have a shared leaf and private counts $t-1,t-2$. Thus there are
\[
 3(I-2t+1)+6(t-1)=3(I-1)>s
\]
repairs, since $I\ge n-E-13\ge s/2-7.5$ and $s\ge1296$. The two sets of repairs are disjoint: one targets isolates and the other targets leaves of another star.
\end{proof}

Every spanning subgraph of a star forest is again a star forest.
\begin{lemma}\label{stars}
No minimal graph is a star forest.
\end{lemma}
\begin{proof}
Suppose one exists. Choose the smallest positive component size $t$ in edges among all minimal star forests. Take a witness with $p$ nontrivial stars, $E$ edges and $I=n-E-p$ isolates. By Lemma~\ref{shortstar}, $t>D_0$. Since $7D_0>s$ and $pt\le E\le s$, we have $p\le6$. At any positive stage obtained by adding disjoint stars smaller than $t$, every minimal positive subgraph ignores the added stars. Hence all $E$ original edges remain sensitive.

If $p=6$, then $t\le s/6$ and $E+t\ge7t>s$. Grow two disjoint stars to size $t-1$ as in Lemma~\ref{shortstar}. The last step has at least $I-2t+1$ fresh choices, and $E+I-2t+1=n-5-2t>s$. The same shared-leaf argument gives $3(I-1)>s$ repairs after an original leaf deletion, since $I\ge n-s-6$.

It remains to consider $p\le5$. Then $I\ge E+I-s=n-p-s\ge s/2+1/2$.
Fix the chosen center and one isolate as two centers. Use the $t$ old leaves and the remaining $I-1$ isolates as $N=t+I-1$ rows. Vary only the edges from the rows to the two centers. Both centers are interchangeable, as are all rows before placing those edges. This is a restriction of the original graph problem with four possible row types $(00,10,01,11)$, as in the configuration representation of Gao et al.~\cite[Section~3, p.~86]{gao}. Their label-propagation arguments~\cite[Lemmas~2--3, pp.~87--88]{gao} are a methodological precedent; the fixed background and the sensitivity constraints here are different.

Write $(u,v,z)$ for the counts of rows joined only to the first center, only to the second, and to both. They determine the graph up to isomorphism. Set
\[
 A=t-1,\quad J=\min(A,\floor{s/2}),\quad Z=A-J,
 \qquad X_z(j)=(A-z,j,z),\quad Y_z(j)=(t-z,j,z).
\]
In the large-star case $2t>s$ we show $X_z(j)$ is negative and $Y_z(j)$ positive for $0\le j\le J$ and $0\le z\le Z$. For $2t\le s$ we only need the layer $z=0$. The counts are feasible since $I$ is integral and $I>s/2$, so $J\le I-1$.

At $z=0$ the two variable components are stars or isolates. Any minimal positive subgraph must discard every edge of either variable star with fewer than $t$ edges, by our choice of $t$ among minimal star forests. The other components are unchanged in the input. Thus $X_0(j)$ is negative, since discarding both small stars leaves a proper subgraph of the original minimal graph. At any positive $Y_0(j)$ all $E$ original deletions are sensitive by the same argument. Starting with $Y_0(0)$ positive, the $I-1-j$ equivalent fresh additions at the second center preserve positivity for $j<J$, because $E+I-1-j=n-p-1-j\ge n-p-J\ge s+1/2>s$.

If $2t\le s$, then $J=A$ and the negative $X_0(A)$ has $2(I-t+1)$ repairs by adding a fresh leaf to either center. If $E+t\le s$, then $I-t+1\ge n-p-s+1>s/2$, already impossible. If $E+t>s$, the $t$ ways to connect the second center to a first leaf at $Y_0(t-2)$ preserve positivity, since its $E$ original deletions are sensitive. This gives another $2(t-1)$ repairs at $X_0(A)$ by joining either center to a private leaf of the other. The total is $2I>s$ since $I\ge I+E-s>s/2$.

Suppose now $2t>s$. At a layer $z\le Z$ with the claimed labels, each $Y_z(j)$ has $t-z$ sensitive first-only deletions to $X_z(j)$. Adding the other edge on such a row must preserve positivity because $2(t-z)\ge2(J+1)>s$. Hence $Y_{z+1}(j)$ is positive, even for the last layer. At $X_z(j)$ there are $I-j$ fresh first additions to $Y_z(j)$ and $j$ additions on second-only rows to $Y_{z+1}(j-1)$, omitting the latter when $j=0$. This gives $I$ distinct repairs: the first class uses zero rows and the second uses second-only rows.

For $z<Z$ the $A-z$ additions on first-only rows must lead to a negative $X_{z+1}(j)$ since $I+A-z\ge I+J+1>s$ (here $J=\floor{s/2}$). This proves the induction. At $X_Z(J)$ both private counts are $J$. Exchanging centers gives a second set of $I$ repairs, all in the other column; the two sets of edge coordinates are disjoint. Again $2I>s$, a contradiction.
\end{proof}
\section{Partial covers and protected edges}\label{partialcover}
Let $a$ be the least vertex-cover size of any minimal graph. A positive graph covered by one vertex would contain a minimal star forest. Thus $a\ge2$ by Lemma~\ref{stars}. Choose a minimal graph $G$ attaining it. We construct a set $B$ with $b_*=|B|+1\le a$, outside which the induced graph is a star forest.

If $a\le2s/5$, take a minimum cover and remove its vertex having the fewest outside neighbors. Every vertex of a minimum cover has an outside neighbor (otherwise that vertex could be removed from the cover). Each edge from the cover to its complement is counted exactly once in the sum of outside degrees, which is at most $s$. Then $b_*=a$ and outside $B$ is a single star of size at most $s/a$ and isolates.

If $a>2s/5$, remove vertices from $G$ of current degree at least three until none remain. The remaining components are paths (including single vertices) or cycles, since the maximum degree is at most two. In a path on $v$ vertices remove vertices numbered $4,8,\ldots,4\floor{v/4}$ along the path, leaving paths of order at most three. The cost is zero for $v\le3$ and at most $v/4\le2(v-1)/5$ for $v\ge4$. On a cycle remove $\ceil{v/4}$ vertices spaced with at most three survivors between consecutive removals. This costs at most $2v/5$ since $\lceil v/4\rceil\le(v+3)/4\le2v/5$ for $v\ge5$, and one deletion suffices for $v=3,4$. If the earlier degree-at-least-three removals number $\ell$ and the remaining graph has $e_0$ edges, then $3\ell+e_0\le s$ (each removed edge is charged only once). The total number removed is at most $\ell+2e_0/5\le2s/5<a$. Thus they form the required set $B$. Outside it there are only paths on at most three vertices.

\paragraph{The order of minimization.}
An outside vertex lies in $[n]\setminus B$. A link is an edge from an outside vertex to $B$. The mask of an outside vertex is its set of neighbors in $B$. The outside graph is the induced graph on $[n]\setminus B$, retaining exactly those edges with both ends there. Let $N_i$ count the outside star components with $i$ edges, and $H_i$ count all links from their vertices, including their centers. Choose a positive graph with an outside star forest lexicographically minimizing
\[
 \boxed{(N_{n-1},H_{n-1},N_{n-2},H_{n-2},\ldots,N_1,H_1)} .
\]
Neither edges inside $B$ nor links from outside isolates are in this tuple. Here $B$ has the chosen size throughout. We may vary $B$ itself since relabeling carries any such set onto any other. Lexicographic order compares the first entry where two lists differ. The preceding constructions ensure a candidate exists. The tuple has some $N_i>0$ since otherwise $B$ covers the positive graph and therefore covers a minimal positive subgraph, contrary to the least cover size $a$. Denote the largest and smallest occupied sizes by $M,m$. Lexicographic comparison bounds $M$ by the maximum star size of the initial construction. The large-cover branch has maximum size at most two; hence $M\ge3$ implies the small-cover branch was used. Consequently,
\[
 b_*\le2s/5+1,\qquad M\ge3\ \Longrightarrow\ b_*=a,\quad m\le M\le s/a
 \quad\text{in that case}. \tag{3}
\]

\paragraph{Sensitivity of the fixed edges.}
Fix the chosen outside stars, their links and the graph on $B$. Call these stars the original stars. Allow additional disjoint stars of sizes strictly below $m$ on the remaining vertices outside $B$, with arbitrary masks on those remaining vertices. Every positive graph in this family agrees with the minimum tuple through $H_m$.

\begin{lemma}\label{fixed}
Every minimal positive subgraph of such a positive graph retains all edges of every original star and all their links. Each of those edges is a sensitive deletion at the positive graph.
\end{lemma}
\begin{proof}
For any subgraph losing such an edge, choose the largest original size $i$ affected. Every larger star and all its links remain intact. If an outside edge of an $i$-star is lost, $N_i$ decreases. No smaller star can supply a replacement and a subgraph of a star has at most one nontrivial component. If only links at this size are lost, $N_i$ is unchanged and $H_i$ decreases. Either event gives a tuple strictly smaller than the minimum, regardless of what happens at lower sizes. The subgraph is therefore negative. This argument applies also to a single deletion.
\end{proof}
\paragraph{Counting vertices and deletions.}
Distinguish an original star $T$ of size $m$. If $m=1$, designate either endpoint as center. A plain leaf has empty mask. Let $p$ be the number of plain leaves of $T$, and $D$ the total number of original star edges and their links, each counted once. These are guaranteed sensitive at every positive stage by Lemma~\ref{fixed}.

An original star other than $T$ has as many edges as its order minus one. If it has a link, it contributes at least its order to $D$. If it has none, it is a star component in a minimal positive subgraph by Lemma~\ref{fixed}, so its size exceeds $D_0$ by Lemma~\ref{shortstar}. There can be at most six such stars since $7D_0>s$.
Reserve $v$ vertices for partial copies, counting the new centers. We protect a copy by fixing its edges and its links throughout all subsequent choices of masks. An outside vertex in neither an original star nor a reserved copy is called a \emph{slot}. They are isolated outside $B$ and their masks may vary. Write $L$ for their number. For the total order $U$ of original stars other than $T$, we have
\[
 \begin{split}
 L&=n-(b_*-1)-(m+1)-U-v,\\
 D&\ge m+(m-p)+U-\epsilon,\\
 L+D-s&\ge n-b_*-s-\epsilon+m-p-v, 
 \end{split}\tag{4}
\]
where we take $\epsilon=6$ throughout. Additional stars occupy reserved vertices and never enter $U$. No guaranteed deletion touches a slot, and $D\le s$ because all protected deletions are simultaneously sensitive at the initial positive graph.

The distance-minimization argument below is related to the potential-decreasing neighborhood modifications of Gao et al.~\cite[Lemma~1, pp.~85--86]{gao}. Here it prescribes arbitrary masks while retaining the protected edges.

\begin{lemma}[Prescribing masks and extending copies]\label{slot}
Suppose we start from a positive assignment and keep all edges except the slot links fixed. If $L+D>s$, any list of at most $L+D-s$ masks can be realized on distinct slots at a positive assignment. Alternatively we may attach one slot with a prescribed mask to a reserved center and retain positivity, provided the enlarged star still has size below $m$.
\end{lemma}
\begin{proof}
\emph{Prescribing a list.}
We can prescribe up to $L+D-s$ neighborhoods on distinct slots when this quantity is positive. Because $D\le s$, the capacity $L+D-s$ is at most $L$. Having fixed $j<L+D-s$ distinct matched slots, minimize the total Hamming distance of the remaining slot neighborhoods to the next target among positive assignments preserving the matches. Hamming distance counts differing incidences with $B$. If no slot matches, each remaining slot has a sensitive flip toward the target. These $L-j$ flips together with the $D$ deletions exceed $s$ at this assignment, a contradiction. Fix one new match and repeat.

\emph{One-leaf extension.}
Suppose a protected partial star has a designated center and the next target is a neighborhood $W\subseteq B$. Suppose adding one leaf keeps the copy strictly smaller than $T$ and $L+D>s$. Among positive assignments choose one minimizing
\[
 \sum_{\text{slots }v}|N(v)\triangle W|,
\]
where $N(v)$ is its neighborhood in $B$. If $c$ slots match, the $L-c$ nonmatching slots each have a sensitive distance-decreasing flip. If every join from the designated center to a matching slot were sensitive as well, this single positive input would have at least
\[
 \underbrace{D}_{\text{guaranteed deletions}}
 +\underbrace{(L-c)}_{\text{slot to }B}
 +\underbrace{c}_{\text{center to slot}}>s
\]
distinct sensitive flips. The three sets are disjoint, since no slot touches a guaranteed deletion and the center lies outside $B$. Hence at least one matching slot can be joined preserving positivity. Protect that new leaf. In the next round the remaining slot masks may be chosen afresh. All original stars, their links and completed parts of copies stay fixed. No sensitivities from different rounds are added.

\end{proof}
\subsection{Repair rectangles for small outside stars}\label{copies}
\paragraph{The case $m=1$.}
Start with $v=0$. The capacity $L+D-s\ge n-b_*-s-6\ge s/10-2.5>2x$. Prescribe $\floor{x}$ slots for each endpoint mask in disjoint sets. Delete $T$. The resulting negative graph has at least $(1+\floor{x})^2>s$ repairs, using the original endpoints and their representatives. Swapping representatives with the original endpoints fixes $B$ and restores the positive isomorphism type.

\paragraph{The range $2\le m\le d$.}
Suppose $2\le m\le d$. We use $q$ copies and $y=\floor{s/(q+1)}$ spare representatives. For $m=2$ take $q=18$. Then $b_*+qm+y\le2s/5+37+s/19\le s/2-3$, since $9s/190\ge40$. For $3\le m\le6$ take $q=8$. Then $b_*+qm+y\le s/3+48+s/9\le s/2-3$, since $s/18\ge51$. Here $b_*\le s/m\le s/3$ follows from (3). For $7\le m\le d$ take $q=2$. Convexity gives
\[
 b_*+qm+y\le s/m+2m+s/3\le s/2-3.
\]
Indeed $s/m+2m$ is at most the larger of $s/7+14$ and $s/d+2d\le s/6-3$. Both endpoints are at most $s/6-3$, as in the tree-copy estimate. In every range $b_*+qm+y\le s/2-3$, and therefore $b_*+s+6+qm+y\le3s/2+3<n$.

Choose a last leaf of $T$. Start with $v=0$ and prescribe $q$ copies of the center mask. This is possible since (4) gives $L+D-s\ge n-b_*-s-6\ge qm+y$. Protect all these centers. Grow each to a copy of $T$ minus its last leaf, reproducing the masks in order. With $v$ protected copy vertices we have
\[
 L+D-s\ge n-b_*-s-6-v.
\]
Before each extension $v<qm$, so the one-leaf extension applies. The completed copies have $m-1$ edges, less than $m$. With $v=qm$, prescribe $y$ additional slots having the last leaf's mask.

Delete the original last leaf edge. The resulting graph is negative by Lemma~\ref{fixed}. There are $q+1$ identical center sides and $y+1$ identical leaf representatives including the original ones. All joins across the two sets are repairs. Indeed one can interchange copies preserving the correspondence of their masks and separately interchange the leaf representatives, fixing $B$. This gives $(q+1)(y+1)>s$ repairs and a contradiction.

\section{A common repeated-mask repair bound}\label{repeated}
Suppose $m>d$. Fix the smallest original star $T$, of size $m$, and retain $p,D,L$ from Section~\ref{partialcover}. Let $K$ be an integer such that, after reserving $v$ vertices,
\begin{equation}\label{copycap}\tag{5}
 L+D-s\ge K+m-p-v.
\end{equation}
Equation (4) permits $K=n-b_*-s-6$. We refine this choice in Section~\ref{end}. Let $L_0$ denote the initial number of slots, so $L=L_0-v$. The quantity $D$ remains constant while copies are built.

\begin{lemma}[Repeated-mask repair]\label{generalrepair}
Suppose $m\ge2$, and a mask $R\subseteq B$ occurs on $r\ge2$ leaves of $T$. Let $q\in\{1,2\}$ and suppose $A_0=D+L_0-s-qm\ge0$. Then there is an integer $c$ such that
\[
 c\ge A_0+1,\qquad (q+1)c\le s,
\]
and either
\begin{equation}\label{repaircases}\tag{R}
 A_0+1+r\le c\quad\text{or}\quad
 (q+1)\bigl(c+q(r-1)\bigr)\le s.
\end{equation}
\end{lemma}
\begin{proof}
Choose two leaves with mask $R$. Construct $q-1$ masked copies of $T$ omitting one of these leaves, and a final copy omitting both. A copy includes its center and the prescribed masks of all its vertices. Initially $L_0+D-s=A_0+qm\ge q$, so allocate $q$ distinct center slots by Lemma~\ref{slot}, then attach the prescribed leaves one at a time. At the end the number of reserved vertices is $(q-1)m+(m-1)=qm-1$. The capacity $L+D-s=A_0+qm-v$ is positive at each stage up through this point, so Lemma~\ref{slot} applies; all copies have size below $m$. Original stars and links stay fixed.

Let $a$ denote the original center and $z$ the center of the shorter copy. Among positive assignments preserving the original stars and completed copies, choose $Y$ minimizing the total Hamming distance of the remaining slot masks to $R$. If $c$ slots match, the others each give a distinct sensitive flip toward $R$. Together with the $D$ protected deletions these give
\[
 s\ge D+L-c=s+A_0+1-c,\qquad c\ge A_0+1.
\]
The $c$ joins from $z$ to matching slots have equivalent outcomes, since exchanging two slots of the same mask is an automorphism fixing all reserved vertices. Together with the already counted flips their count exceeds $s$, so all preserve positivity by Lemma~\ref{budget}. Make one such join and delete the edge from $a$ to an original leaf of mask $R$, obtaining a negative graph $X$ by Lemma~\ref{fixed}.

In $X$ there are $q+1$ disjoint center sides with identical center masks and leaf-mask multisets, including $r-1$ private leaves of mask $R$ per center. There are $c$ designated slots of mask $R$: the $c-1$ unused matching slots and the released original leaf. They have no edges outside $B$. Permuting center sides by matching leaves of each mask, and independently permuting the designated slots, fixes $B$ and the remainder. Each of the $(q+1)c$ joins from a center to a designated slot restores the positive isomorphism type preceding deletion. Thus $(q+1)c\le s$.

Return to $Y$. The $r$ joins from $z$ to original leaves of mask $R$ have isomorphic outcomes by permuting these leaves. If sensitive, they are distinct from the $D$ protected deletions (they are additions) and the $L-c$ slot-to-$B$ flips (both endpoints are outside $B$). Hence $s\ge D+L-c+r=s+A_0+1-c+r$, which is the first case.

Otherwise every such join gives a positive graph. In $X$, join any center to a private leaf of mask $R$ at a different center. The two involved centers now share one leaf with mask $R$, and have $r-1$ and $r-2$ private leaves of that mask; every other center has $r-1$. This is exactly the pattern after the positive join from $Y$. All other private leaf masks and center masks agree. In both graphs the designated slot set has $c$ vertices of mask $R$: the original $c$ matching slots in $Y$, and the $c-1$ unused slots together with the released leaf in $X$. Match the involved centers, their shared leaf, the private leaves of each mask, and the designated slots, fixing $B$ and the unchanged vertices: this is an isomorphism. Thus every one of the $q(q+1)(r-1)$ cross-center joins repairs $X$. They are distinct from the center-to-slot repairs, since their targets are private leaves rather than slots. The combined count gives the second inequality in \eqref{repaircases}.
\end{proof}

\begin{lemma}[One or two partial copies]\label{test}
Put $W=K-(q-1)m$ for $q\in\{1,2\}$. If $W>m$, then
\[
\begin{array}{ll}
p\le1 & W\le s/(q+1),\\[2pt]
p\ge2 & \min\{W+1,\ W+(q-1)(p-1)\}\le s/(q+1).
\end{array}
\]
In particular $W\le s/(q+1)$ in both cases, since $q\ge1$ and $p\ge2$ in the second case.
\end{lemma}
\begin{proof}
The initial capacity exceeds $qm$ since $W>m\ge p$ and \eqref{copycap} holds.

If $p\le1$ and $W>s/(q+1)$, grow $q$ copies omitting the same last leaf from each by Lemma~\ref{slot}. At $v=qm$ the integral capacity is at least $W-p>s/(q+1)-1$; prescribe $\floor{s/(q+1)}$ spare slots with that leaf's mask. Deleting the original last leaf edge makes the graph negative, with $(q+1)(\floor{s/(q+1)}+1)>s$ repairs by the rectangle argument of Section~\ref{copies}.

If $p\ge2$, apply Lemma~\ref{generalrepair} with $R=\varnothing$ and $r=p$. By \eqref{copycap}, $A_0\ge W-p>0$. The first case gives $c\ge A_0+1+p\ge W+1$ and $(q+1)c\le s$. The second gives
\[
 s/(q+1)\ge c+q(p-1)\ge W+(q-1)(p-1).
\]
These imply the claimed bounds.
\end{proof}

If $d<m\le D_0$, then $b_*=a\le13$ by (3) and $s/d<14$. Use $q=2$ and $K=n-a-s-6$. Now
\[
 W\ge s/2+11/2-13-6-m\ge s/3+3/2>m,
\]
contrary to Lemma~\ref{test}. Hence $m>D_0$.

\section{Exchanging a center and finishing the proof}\label{end}
Since $m>D_0=s/6-15$ and $s\ge1296$, $7m>7D_0>s$. Thus (3) gives $b_*=a$, $am\le s$, and $a\le6$. Denote the center of $T$ by $A$. Let $b$ count the other original stars. All $b+1$ original stars have at least $m$ edges, and those edges are protected, so $(b+1)m\le D\le s$ and $b\le5$. Let $g$ be the number of links of all original stars minus $m-p$. This is nonnegative because each nonplain leaf of $T$ uses at least one link. Put
\[
 k=a+b-g,\qquad K=n-s-k .
\]
Since $D=m+(U-b)+(m-p)+g$ and $L=n-a-m-U-v$, this choice gives equality in (5).
\begin{lemma}[Exchange]\label{exchange}
We have $km\le s$ and $k\le6$.
\end{lemma}
\begin{proof}
Take a minimal positive spanning subgraph of the minimizing graph of Section~\ref{partialcover}. Every original star edge and link survives by Lemma~\ref{fixed}. This subgraph still minimizes the tuple and has at most $s$ edges.
Call $u\in B$ clean if it has no link to any of the $b$ other stars. Every vertex of $B$ that is not clean is incident with a link to another original star. Such links are among the $g$ links left after reserving one link for each nonplain leaf of $T$. Thus at most $g$ vertices of $B$ are not clean, and at least $|B|-g=a-1-g$ are clean. For a clean vertex exchange $u$ for $A$ in $B$. Outside the new set the other stars remain unchanged, including their link counts. The old leaves of $T$ and old outside isolates are independent. Together with $u$ they give at most one new star, with size
\[
 t_u=|N(u)\setminus(B\cup\{A\})|.
\]
If $t_u<m$, then all tuple entries above $m$ are unchanged and $N_m$ drops. This is impossible even if internal edges change. Hence each clean vertex accounts for at least $m$ edges. Here $N(u)$ is the set of all neighbors in the minimal graph before the exchange. These edges for distinct clean vertices are distinct and disjoint from the original outside edges. The total is at least $(b+1+a-1-g)m$. Hence $km\le s$; since $m>0$, $7m>s$ and $k$ is integral, $k\le6$.
\end{proof}

Since $a\ge2$, we have $m\le s/2$. If $K>s/2$, Lemma~\ref{test} with $q=1$ gives a contradiction. Hence $K\le s/2$, so $k\ge\Delta/2\ge11/2$, and Lemma~\ref{exchange} forces $k=6$. Together with $km\le s$ and $K=n-s-k\ge s/2-1/2$, this gives
\[
 k=6,\qquad m\le s/6,\qquad s/2-1/2\le K\le s/2. \tag{6}
\]
\paragraph{The last exceptional case.}
Under (6), any mask $R$ occurring on $r\ge2$ leaves of $T$ satisfies
\begin{equation}\label{repeat}\tag{7}
 r\le p+s/2-K.
\end{equation}
Apply Lemma~\ref{generalrepair} with $q=1$. Here $A_0=K-p\ge0$, since $K\ge s/2-1/2$ and $p\le m\le s/6$. The first case gives $c\ge K-p+1+r$ with $2c\le s$; the second gives $c+r-1\le s/2$ with $c\ge K-p+1$. Both imply \eqref{repeat}.

Now $g=a+b-6\le5$. Each leaf with at least two neighbors in $B$ consumes at least one of these $g$ excess links. If $p\le1$, at least $m-6$ leaves have singleton masks. Since $m>D_0\ge201$ and $|B|\le5$, some singleton mask occurs at least twice, contrary to \eqref{repeat} and $p+s/2-K\le1+1/2$. Therefore $p\ge2$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Use two partial copies. By (6), $W=K-m\ge s/3-1/2>m$. The repeated-mask argument gives $p\ge2$, so both $W+1$ and $W+p-1$ are at least $s/3+1/2$. This contradicts Lemma~\ref{test} for $q=2$. The assumption $3s(f)<2n-10$ is impossible, proving the claimed integer bound.
\end{proof}

\clearpage
\bibliographystyle{unsrt}
\bibliography{ref}
\end{document}